\documentclass[12pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[margin=25mm]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\adj}{adj}
\title{Best approximations by matrix continued fractions}
\author{}
\thanks{Tomislav Pejkovi\'c proposed the topic and guided the research presented in this paper. Department of Mathematics, Faculty of Science, University of Zagreb, Bijeni\v{c}ka cesta~30, 10000 Zagreb, Croatia (\texttt{pejkovic@math.hr}).}
\date{}
\hypersetup{pdftitle={Best approximations by matrix continued fractions},pdfauthor={},pdfsubject={Number Theory (math.NT)},pdfkeywords={Matrix continued fractions, best approximations, quadratic lattices}}
\allowdisplaybreaks[2]
\begin{document}
\begin{abstract}
Let $V$ be a real linear space of square matrices, defined over $\Q$, such that every nonzero element of $V$ is invertible and has its inverse in $V$. The determinant defines a norm on $V$, in which we choose nearest integral matrices as partial quotients. Using a height defined by the denominator lattice of a rational matrix, we prove that all convergents are defined and are best approximations of the first kind if and only if they are all defined and are best approximations of the second kind. Precisely seven quadratic lattice types occur, of dimension at most four. For this classification it suffices to require that the convergent formed from the first two partial quotients of each nonintegral rational matrix be defined and be a best approximation of the first kind. In all seven cases rational expansions are finite and infinite expansions converge. The classification includes the Gaussian and Eisenstein algorithms and yields best approximation theorems in dimensions three and four. We also obtain a Legendre-type criterion and bounds for the degree of the field generated by the entries of a matrix with an eventually periodic expansion.
\end{abstract}
\maketitle

\noindent\textbf{Use of artificial intelligence.} The research was carried out under human direction from the choice of topic and research questions to the selection of results for the paper. OpenAI's ChatGPT assisted in developing the constructions and proofs, checking computations and references, and drafting and revising the manuscript. Anthropic's Claude reviewed the first version and suggested mathematical and expository improvements. The proofs have not been independently verified by a human referee or formally verified.

\section{Introduction}
Nearest-integer continued fractions for complex numbers can be defined using Gaussian or Eisenstein integers as partial quotients. The corresponding convergents and their approximation properties have been studied by Lakein~\cite{Lakein}, Dani~\cite{Dani,DaniE} and Hines~\cite{Hines}. Continued fractions with noncommutative terms were studied by Wedderburn~\cite{Wedderburn}, and Beardon~\cite{Beardon} proved a convergence theorem for continued fractions in Clifford algebras. A geometric theory of continued fractions in higher dimensions is developed by Lukyanenko and Vandehey~\cite{LVerg,LVimp,LVlag}. We study nearest-integer continued fractions in spaces of real matrices, with the aim of determining precisely when their convergents are best approximations.

Let $V$ be a nonzero real linear subspace of $M_N(\R)$ with a basis of rational matrices. Assume that every nonzero $X\in V$ is invertible and that $X^{-1}\in V$. Put
\begin{equation}\label{eq:basic}
 L=V\cap M_N(\Z),\qquad V_{\Q}=V\cap M_N(\Q),\qquad q(X)=|\det X|^{2/N}.
\end{equation}
In Proposition~\ref{prop:structure} we show that $q$ is a positive definite quadratic form on $V$. We write $|X|=\sqrt{q(X)}$. Starting with $X_0=X\in V$, choose $A_n\in L$ so that $|X_n-A_n|$ is minimal. Put $R_n=X_n-A_n$. If $R_n=0$, the expansion terminates. Otherwise, set
\begin{equation}\label{eq:algorithm}
 X_{n+1}=R_n^{-1}.
\end{equation}
If there is more than one nearest lattice point, any of them may be chosen. We write $C_n=[A_0;\ldots,A_n]$ for the convergent, evaluated by successive matrix inversions and additions from right to left. We say that $C_n$ is defined if all these inverses exist. This condition is not automatic, even when the complete quotients are defined.

For $C\in V_{\Q}$ put
\begin{equation}\label{eq:height}
 d(C)=[\Z^N:\{v\in\Z^N:Cv\in\Z^N\}],\qquad H(C)=d(C)^{2/N}.
\end{equation}
For $N=1$ the height of a reduced fraction $p/d$ is $d^2$. We say that $C\in V_{\Q}$ is a best approximation of the first kind to $X$ if
\begin{equation}\label{eq:first}
 |X-C|\le |X-S| \quad\text{for every } S\in V_{\Q}\text{ with }H(S)\le H(C).
\end{equation}
It is a best approximation of the second kind if
\begin{equation}\label{eq:second}
 H(C)q(X-C)\le H(S)q(X-S) \quad\text{whenever }H(S)\le H(C).
\end{equation}
Every best approximation of the second kind is also a best approximation of the first kind.

\begin{theorem}\label{thm:main}
For any fixed choice of nearest lattice points in~\eqref{eq:algorithm}, the following conditions are equivalent.
\begin{enumerate}
\item All convergents of every input are defined and are best approximations of the second kind.
\item All convergents of every input are defined and are best approximations of the first kind.
\item For every $X\in V_{\Q}\setminus L$, the convergent $C_1$ is defined and is a best approximation of the first kind.
\item In some integral basis of $L$, the form $q$ is one of
\begin{equation}\label{eq:seven}
\begin{gathered}
 x^2,\quad 2x^2,\quad 3x^2,\quad x^2+y^2,\quad x^2+xy+y^2,\\
 x^2+y^2+z^2+xy-xz,\quad x^2+y^2+z^2+t^2+xt+yt+zt.
\end{gathered}
\end{equation}
\end{enumerate}
If these conditions hold, the expansion is finite exactly for the matrices in $V_{\Q}$, and the convergents of every infinite expansion tend to the input. In particular $\dim V\le4$.
\end{theorem}

The lattices in~\eqref{eq:seven} are $A_1$, its two indicated rescalings, $A_1\oplus A_1$, $A_2$, $A_3$ and $D_4$, with the normalization $q(e)=1$ for the roots of $A_1,A_2,A_3$ and $D_4$. For $q(x)=kx^2$ on $\Z$, the height of a reduced fraction $b/d$ is $d^2/\gcd(d,k)$ (see~\eqref{eq:h-formula} and~\eqref{eq:Hh}). After rescaling, the cases $k=2,3$ give nearest-multiple continued fractions with partial quotients in $\sqrt{k}\,\Z$, related to Rosen's continued fractions~\cite{Rosen,RosenSchmidt} for the Hecke groups with parameters $\sqrt2$ and $\sqrt3$.

The lattices $A_1\oplus A_1$ and $A_2$ give the Gaussian and Eisenstein nearest-integer algorithms, respectively. Lakein's best approximation result~\cite{Lakein} for these two rings is described in the remark following Lemma~2 of Hines~\cite{Hines}. For Eisenstein integers, Dani~\cite[Theorem~1.1]{DaniE} proved a second-kind inequality with a factor $1/2$. Our theorem also gives algorithms with best approximations in dimensions three and four, corresponding to $A_3$ and $D_4$. The latter includes a continued fraction algorithm over the Hurwitz quaternions. For earlier work on approximation in the quaternions, see Schmidt~\cite{Schmidt}.

The Euclidean minimum of $q$ on $L$ is
\begin{equation}\label{eq:E}
 E(q)=\max_{X\in V}\min_{A\in L}q(X-A).
\end{equation}
If $E(q)<1$, the norm of every remainder is at most $\sqrt{E(q)}<1$. Theorem~\ref{thm:main} shows that the best approximation property forces this inequality as well as integrality of $q$. The proof of necessity begins with the least height of a nonintegral rational matrix. We then study the short vectors of $L$ using the first two partial quotients of suitable rational matrices. The proof of sufficiency uses a quadratic inequality on the Voronoi cell of $D_4$ for six of the lattices, and a scalar argument for $3x^2$.

Section~\ref{sec:algebra} establishes the algebraic structure of $V$ and the convergence and approximation properties for $E(q)<1$. Sections~\ref{sec:rigidity}--\ref{sec:positive} prove Theorem~\ref{thm:main}. In Section~\ref{sec:examples} we give matrix realizations, prove results on eventual periodicity, and exhibit a convergent algorithm with $E(q)>1$.

\section{Matrix spaces and rational approximation}\label{sec:algebra}
\begin{proposition}\label{prop:structure}
The function $q$ in~\eqref{eq:basic} is a positive definite quadratic form. There is a linear involution $J$ on $V$, preserving $q$, such that for every nonzero $X\in V$,
\begin{equation}\label{eq:involution}
 X^{-1}=\frac{JX}{q(X)}.
\end{equation}
In an integral basis of $L$, we have $q=\delta q_0$, where $q_0$ is an integral primitive quadratic form and $\delta>0$ has integral square. If $\dim V=1$, then $\delta\in\Z$ and $J(L)=L$. If $\delta$ is irrational, $\dim V$ is even. If all matrices in $V$ are symmetric, then $J$ is the identity and $q$ is integral on $L$.
\end{proposition}
\begin{proof}
For $X\ne0$ and $Y\in V$, differentiation of $(X+tY)^{-1}$ at $t=0$ gives $X^{-1}YX^{-1}\in V$. Replacing $X$ by its inverse, we obtain $XYX\in V$, which also holds for $X=0$. Fix a nonzero rational matrix $A\in V$ and put $W=A^{-1}V$. This space contains the identity $I$ and is closed under inversion, since for nonzero $X\in V$,
\begin{equation*}
 (A^{-1}X)^{-1}=A^{-1}(AX^{-1}A)\in W.
\end{equation*}
For $Y\in W$, expanding $(I-tY)^{-1}$ near zero shows that all powers of $Y$ belong to $W$. The commutative finite-dimensional algebra $\R[Y]\subset W$ has no zero divisors and is therefore a field. Consequently the minimal polynomial of $Y$ over $\R$ is linear or irreducible quadratic. In the latter case its two conjugate roots occur with equal multiplicity in the characteristic polynomial. Writing $a=\Tr(Y)/N$, in both cases we have
\begin{equation*}
 Y^2-2aY+q_W(Y)I=0,\qquad q_W(Y)=2a^2-\frac{\Tr(Y^2)}N.
\end{equation*}
The form $q_W$ is positive definite, and $|\det Y|=q_W(Y)^{N/2}$. Thus $q(X)=q(A)q_W(A^{-1}X)$ is a positive definite quadratic form on $V$. Moreover
\begin{equation*}
 q(X)X^{-1}=q(A)(2aI-A^{-1}X)A^{-1},\qquad a=\frac{\Tr(A^{-1}X)}N,
\end{equation*}
which is linear in $X$. Call this map $J$. Taking determinants gives $q(JX)=q(X)$, and applying~\eqref{eq:involution} twice gives $J^2X=X$.

Since $A$ is rational, $q$ is proportional to a rational quadratic form. Write $q=\delta q_0$, where $\delta>0$ and the integral coefficients of $q_0$ have greatest common divisor one. The map $J/\delta$ is rational, as is seen by evaluating $q_0(X)X^{-1}$ on a rational basis. Its square is $\delta^{-2}I$, so $\delta^2\in\Q$.

If $\dim V\ge2$, then $N$ is even. Otherwise, for independent $X,Y\in V$, the determinant of $X\cos\theta+Y\sin\theta$ would change sign on $[0,\pi]$ and vanish somewhere. Since $\det X=\pm q(X)^{N/2}$ with constant sign on $V\setminus\{0\}$, Gauss's lemma applied to the primitive polynomial $q_0^{N/2}$ shows that $\delta^{N/2}$ is an integer. It follows that $\delta^2$, which is rational, is an integer.

In dimension one a primitive generator $A$ of $L$ satisfies $A^2=cI$ with $c\in\Z\setminus\{0\}$. Thus $q(xA)=|c|x^2$ and $J(A)=\pm A$. If $\delta$ is irrational, the rational linear map $\delta J$ squares to $\delta^2I$ and gives $V_{\Q}$ the structure of a vector space over $\Q(\delta)$, so $\dim V$ is even. Finally, if all matrices in $V$ are symmetric, the $-1$ eigenspace of $J$ is zero, since $JX=-X$ for $X\ne0$ would imply $X^2=-q(X)I$. Hence $X^2=q(X)I$ for every $X\in V$, which implies integrality on $L$.
\end{proof}

Taking determinants in $X^{-1}-Y^{-1}=X^{-1}(Y-X)Y^{-1}$ gives, for nonzero $X,Y\in V$,
\begin{equation}\label{eq:conformal}
 q(X^{-1}-Y^{-1})=\frac{q(X-Y)}{q(X)q(Y)}.
\end{equation}
For the relation between matrix inversion and Jordan subalgebras, see Huhtanen~\cite{Huhtanen}. Conversely, every positive definite integral quadratic form $q$ in $m$ variables can be realized as the determinant form of such a matrix space. To see this, choose a bilinear form $b$ with integral coefficients such that $b(x,x)=q(x)$, for example by taking an upper triangular coefficient matrix. On the exterior algebra of $\R^m$, let $W_x$ be exterior multiplication by $x$ and $D_x$ contraction with the linear functional $b(x,\cdot)$. On a decomposable element,
\begin{equation*}
 D_x(v_1\wedge\cdots\wedge v_k)=\sum_{j=1}^k(-1)^{j-1}b(x,v_j)v_1\wedge\cdots\wedge\widehat{v_j}\wedge\cdots\wedge v_k.
\end{equation*}
The operator $D_x$ vanishes in degree zero. The formula gives $W_x^2=D_x^2=0$ and $D_xW_x+W_xD_x=q(x)I$. Thus $M(x)=W_x+D_x$, written in the standard exterior basis, is a matrix of order $2^m$ with $M(x)^2=q(x)I$. It is integral for integral $x$. Conversely, $M(x)$ sends the degree-zero basis element $1$ to $x$, so $x$ is integral whenever $M(x)$ is integral. Hence the determinant form of the space $\{M(x):x\in\R^m\}$ is $q$, and its integral lattice is the image of $\Z^m$.

\begin{lemma}\label{lem:height}
For every rational matrix $C$ and every integral matrix $A$ of the same order, $d(C+A)=d(C)$. If $C$ is invertible, then
\begin{equation}\label{eq:d-inverse}
 d(C^{-1})=|\det C|d(C).
\end{equation}
For distinct $C,S\in V_{\Q}$ we have
\begin{equation}\label{eq:sep}
 H(C)H(S)q(C-S)\ge1.
\end{equation}
\end{lemma}
\begin{proof}
The translation identity follows from the definition of $d$. Multiplication by $C$ maps the denominator lattice of $C$ bijectively onto that of $C^{-1}$, so comparison of covolumes gives~\eqref{eq:d-inverse}. For the last assertion choose integral basis matrices $Q_C,Q_S$ for the denominator lattices of $C,S$, respectively. The integral block matrix with block columns $(CQ_C,Q_C)^T$ and $(SQ_S,Q_S)^T$ has determinant of absolute value
\begin{equation*}
 |\det(C-S)|d(C)d(S).
\end{equation*}
This is a nonzero integer, as $C-S$ is invertible. Raising to the power $2/N$ proves~\eqref{eq:sep}.
\end{proof}
In particular $H(C)\ge1$, with equality exactly for $C\in L$, and the height satisfies
\begin{equation}\label{eq:Hlaw}
 H(C+A)=H(C),\qquad H(C^{-1})=q(C)H(C).
\end{equation}

\begin{theorem}\label{thm:convergence}
Suppose $E=E(q)<1$. Every convergent is defined. The expansion of $X$ is finite if and only if $X\in V_{\Q}$. For all convergents,
\begin{align}
 H(C_n)q(X-C_n)&=\prod_{j=0}^n q(R_j),\label{eq:error}\\
 H(C_n)H(C_{n-1})q(C_n-C_{n-1})&=1\qquad(n\ge1).\label{eq:adjacent}
\end{align}
In particular
\begin{equation}\label{eq:estimates}
 |X-C_n|\le E^{(n+1)/2},\qquad H(C_n)|X-C_n|<\frac{\sqrt E}{1-E}.
\end{equation}
If $S\in V_{\Q}$ satisfies
\begin{equation}\label{eq:legendre}
 H(S)|X-S|<\frac{1-E}{4},
\end{equation}
then $S$ is a convergent of $X$.
\end{theorem}
\begin{proof}
At each step at which a rational expansion does not terminate, $d(X_{n+1})=q(R_n)^{N/2}d(X_n)<d(X_n)$. Hence the expansion terminates. Conversely, a finite expansion represents a rational matrix, once all the required inverses have been shown to exist.

Consider the block matrix product
\begin{equation}\label{eq:block}
 \begin{pmatrix}A_0&I\\I&0\end{pmatrix}\cdots\begin{pmatrix}A_n&I\\I&0\end{pmatrix}=\begin{pmatrix}P_n&P_{n-1}\\Q_n&Q_{n-1}\end{pmatrix}.
\end{equation}
Here $P_{-1}=I$, $Q_{-1}=0$, $P_0=A_0$ and $Q_0=I$. Right multiplication gives the continuant recurrences $P_n=P_{n-1}A_n+P_{n-2}$ and $Q_n=Q_{n-1}A_n+Q_{n-2}$ for $n\ge1$ (cf.~\cite{Wedderburn}). Using~\eqref{eq:algorithm}, we obtain
\begin{equation}\label{eq:prod}
 XQ_n-P_n=(-1)^n R_0R_1\cdots R_n.
\end{equation}
Indeed, $XQ_0-P_0=R_0$. The induction follows from the recurrences and $R_{n-1}A_n-I=-R_{n-1}R_n$ for $n\ge1$.

The graph of $Y\in V$ is the subspace $\{(Yv,v):v\in\R^N\}$. Each factor in~\eqref{eq:block} maps such graphs, together with the subspace $\R^N\oplus0$ representing infinity, according to $Y\mapsto A_j+Y^{-1}$, with zero and infinity interchanged by inversion. The first block column of the product therefore either has invertible $Q_n$, or has $Q_n=0$ and invertible $P_n$. The latter case contradicts~\eqref{eq:prod}, since $|\det P_n|$ would be a positive integer bounded by $E^{N(n+1)/2}<1$. Applying the argument to every suffix of the sequence $A_0,\ldots,A_n$, we see that its value in $V\cup\{\infty\}$ belongs to $V$. No suffix occurring as a denominator can be zero, since the next longer suffix would have value infinity. Thus all the inverses in $[A_0;\ldots,A_n]$ exist, and $C_n=P_nQ_n^{-1}$.

The matrix in~\eqref{eq:block} is unimodular over $\Z$. Hence the columns of $Q_n$ form a basis of the denominator lattice of $C_n$. Indeed, if $v\in\Z^N$ and $C_nv\in\Z^N$, multiplication of $(C_nv,v)^T$ by the integral inverse of~\eqref{eq:block} gives $(Q_n^{-1}v,0)^T\in\Z^{2N}$. Thus $d(C_n)=|\det Q_n|$, and taking determinants in~\eqref{eq:prod} gives~\eqref{eq:error}. For~\eqref{eq:adjacent}, substitute $P_j=C_jQ_j$ for $j=n,n-1$ in the determinant of the block product. Its absolute value is $|\det(C_n-C_{n-1})|d(C_n)d(C_{n-1})=1$.

Write $\rho=\sqrt E$, $\varepsilon_n=\sqrt{H(C_n)}|X-C_n|$ and $\eta_n=\sqrt{H(C_n)}\varepsilon_n$. By~\eqref{eq:error}, $\varepsilon_n\le\rho^{n+1}$ and $\varepsilon_n\le\rho\varepsilon_{n-1}$. The triangle inequality and~\eqref{eq:adjacent} give
\begin{equation*}
 \sqrt{H(C_n)}\varepsilon_{n-1}\le1+\rho\eta_{n-1},\qquad \eta_n\le\rho+\rho^2\eta_{n-1}.
\end{equation*}
Since $\eta_0\le\rho$, induction gives~\eqref{eq:estimates}. Convergence holds in every matrix norm, since all norms on $V$ are equivalent.

To prove~\eqref{eq:legendre}, choose the least $n$ such that $\sqrt{H(S)}\varepsilon_n\le1/2$. Such an index exists by the bound on $\varepsilon_n$ for infinite expansions, and because the last error is zero for finite expansions. If $n\ge1$, the preceding estimate and the minimality of $n$ give
\begin{equation*}
 \sqrt{H(C_n)}\le\frac{2\sqrt{H(S)}}{1-E},
\end{equation*}
and this also holds for $n=0$, since $H(C_0)=1$. If $S\ne C_n$, then by~\eqref{eq:sep} and~\eqref{eq:legendre},
\begin{align*}
 1&\le\sqrt{H(S)H(C_n)}|S-C_n|\\
 &\le\frac12+\frac{2H(S)|X-S|}{1-E}<1.
\end{align*}
This contradiction proves the assertion.
\end{proof}

For an integral quadratic form $q$ on a lattice $L$, define the height of a rational point $x$ by
\begin{equation}\label{eq:h}
 h(x)=\min\{k\in\Z_{>0}:kx\in L,\ kq(x)\in\Z\}.
\end{equation}
If $x=v/d$, where $d$ is the least positive integer with $dx\in L$, then
\begin{equation}\label{eq:h-formula}
 h(x)=\frac{d^2}{\gcd(d,q(v))}.
\end{equation}
Suppose that $q$ is integral and $J(L)=L$. Then $h$ has the same transformation rules as $H$. Translation by an element of $L$ preserves the two conditions in~\eqref{eq:h}. For inversion, the integral vector $(k,kx,kq(x))$ is primitive for $k=h(x)$. Exchanging its first and last coordinates and applying $J$ to the middle coordinates again gives a primitive integral vector. Thus $h(x^{-1})=q(x)h(x)$ for $x\ne0$. In particular, if $E(q)<1$, induction backwards from the last partial quotient of a rational expansion gives
\begin{equation}\label{eq:Hh}
 H(x)=h(x)\qquad(x\in V_{\Q}).
\end{equation}

If $q$ is integral and $J(L)=L$, the condition $E(q)<1$ is also necessary for every rational expansion to be finite. Indeed, if $E(q)>1$, choose a rational point $r$ in the interior of the Voronoi cell of zero with $q(r)>1$. Then $r^{-1}=Jr/q(r)$ is in the same interior, so the first two partial quotients are zero and the iteration alternates between $r$ and $r^{-1}$. If $E(q)=1$, the Voronoi cell, which is a rational polytope, has a rational vertex with $q$-value one. Starting there, every choice of a nearest lattice point gives a remainder $r$ with $q(r)=1$. Its inverse $Jr$ belongs to the cell and again has $q$-value one. This gives an infinite expansion for any choice of nearest lattice points. An example in Section~\ref{sec:examples} shows that the conclusion need not hold if $J(L)\ne L$.

The classification of positive definite integral Euclidean quadratic forms gives $\dim V\le10$ when $E(q)<1$ (see~\cite{Nebe,ClarkJagy}). Indeed, $q=\delta q_0$ with $\delta\ge1$, so $E(q_0)\le E(q)<1$.
\section{Integrality and the Euclidean minimum}\label{sec:rigidity}
Throughout Sections~\ref{sec:rigidity} and~\ref{sec:negative}, assume condition~(3) of Theorem~\ref{thm:main}. We use the notation
\begin{equation*}
 P=\{r\in V:|r|\le |r-a|\text{ for all }a\in L\},\qquad \mu=\min_{a\in L\setminus\{0\}}q(a).
\end{equation*}
Thus $P$ is the closed Voronoi cell of zero, described by the inequalities $|B(r,a)|\le q(a)$ for all $a\in L$, where $B(x,y)=q(x+y)-q(x)-q(y)$. It is a centrally symmetric compact convex polytope. The open ball of radius $\sqrt\mu/2$ about zero is contained in its interior, and $E(q)=\max_{r\in P}q(r)$. We write $\iota(x)=x^{-1}$ for $x\ne0$ in the matrix space.

If $a\in L\setminus\{0\}$ and both $r$ and $X=\iota(a+r)$ are in the interior of $P$, the first two partial quotients of $X$ are $0,a$. Condition~(3) requires that $\iota(a)$ be at least as close to every such rational $X$ as any rational point of height at most $q(a)$. The following lemma expresses this comparison for a rational point of the form $\iota(a+w)$.

\begin{lemma}\label{lem:local}
Let $a\in L\setminus\{0\}$, let $w\in V_{\Q}\setminus\{0\}$ with $a+w\ne0$, and let $r\in V_{\Q}\cap\operatorname{int}P$ be nonzero with $\iota(a+r)\in\operatorname{int}P$. If
\begin{align}
 H(w)q(a+w)&\le q(a),\label{eq:local-h}\\
 q(a)q(r-w)&<q(a+w)q(r),\label{eq:local-e}
\end{align}
then condition~(3) of Theorem~\ref{thm:main} fails.
\end{lemma}
\begin{proof}
The first two partial quotients of $X=\iota(a+r)$ are uniquely determined and equal to $0,a$. Thus $c=\iota(a)$ is a convergent of height $q(a)$. The rational point $s=\iota(a+w)$ has height $q(a+w)H(w)$ by~\eqref{eq:Hlaw}, and $q(X-s)<q(X-c)$ by~\eqref{eq:conformal} and~\eqref{eq:local-e}. These inequalities contradict condition~(3).
\end{proof}
In particular, suppose $w\in P$ satisfies~\eqref{eq:local-h} and $\iota(a+w)\in\operatorname{int}P$. Then the lemma applies with $r=\theta w$ for rational $0<\theta<1$ sufficiently close to one, since the left side of~\eqref{eq:local-e} tends to zero and the right side tends to a positive number. The same argument applies when $\iota(a+w)$ is on the boundary of $P$, provided that $\iota(a+\theta w)\in\operatorname{int}P$ for such $\theta$.

\begin{lemma}\label{lem:minheight}
Suppose $\mu>1$. Then $\mu$ is the least height of a nonintegral rational matrix, and every rational matrix $X$ of height $\mu$ differs by an integral matrix from $\iota(a)$ for some $a\in L$ with $q(a)=\mu$. Moreover $\mu=\sqrt p$ or $\mu=p$ for a prime $p$. For each $e\in L$ with $q(e)=\mu$, the matrix $w=\iota(e)$ satisfies $pw\in L$.
\end{lemma}
\begin{proof}
For any nonintegral rational matrix $X$, its convergent $C_1=A_0+\iota(A_1)$ has height $q(A_1)\ge\mu$. If $H(X)\le q(A_1)$, comparison with $X$ itself forces $C_1=X$. Thus $H(X)\ge\mu$, with equality only if $X=A_0+\iota(A_1)$ and $q(A_1)=\mu$. Choose $e\in L$ with $q(e)=\mu$. Then $w=\iota(e)$ is nonintegral and has height $\mu$, so the bound is attained.

Clear the denominators of $w$ and take the Smith normal form of the resulting integral matrix. Dividing by the common denominator gives a diagonal form of $w$ under integral unimodular row and column operations. The denominator index is the product of the reduced denominators of the diagonal entries. If two primes divide these denominators, multiplication by a suitable power of one of them removes that prime from the denominators and leaves the other. This gives a nonintegral matrix in $V$ of smaller height. If a prime square divides any denominator, multiplication by that prime likewise gives a nonintegral matrix of smaller height. Hence $d(w)=p^k$ and $pw\in L$ for some prime $p$ and $1\le k\le N$.

The Smith invariants of the integral matrix $e=w^{-1}$ are then $1$ and $p$, with exactly $k$ equal to $p$. Since $e$ has least nonzero $q$-value in $L$, we have $e/p\notin L$. Comparing the height $H(e/p)=p^{2(N-k)/N}$ with $\mu=p^{2k/N}$ gives $k\le N/2$. By Proposition~\ref{prop:structure}, $\mu^2$ is an integer, so $4k/N$ is a positive integer at most two. This yields $\mu=\sqrt p$ or $\mu=p$.
\end{proof}

Write $q=\delta q_0$ as in Proposition~\ref{prop:structure}. Since $\mu=\delta\min_{a\in L\setminus\{0\}}q_0(a)$ and $\delta^2\in\Z$, Lemma~\ref{lem:minheight} implies that, if $\delta$ is irrational, then $q=\sqrt p\,q_0$ and $\min_{a\ne0}q_0(a)=1$ for a prime $p$. If $q$ is integral but imprimitive, it must have the form $q=pq_0$ with $\min_{a\ne0}q_0(a)=1$.

We also have
\begin{equation}\label{eq:E-mu}
 E(q)\le\mu\qquad\text{if }\mu\ge\sqrt2.
\end{equation}
Indeed, if a rational $r\in\operatorname{int}P$ satisfies $q(r)>\mu$, choose $a\in L$ with $q(a)=\mu$, changing its sign if necessary so that $B(a,r)\ge0$. Then $q(a+r)>2\mu\ge4/\mu$, so $\iota(a+r)$ is in the open ball of radius $\sqrt\mu/2$. Its convergent $\iota(a)$ has height $\mu$. By~\eqref{eq:conformal}, the ratio of the squared error of this convergent to that of the approximation by zero is $q(r)/q(a)>1$, contrary to condition~(3). Density of rational points proves~\eqref{eq:E-mu}.

\begin{proposition}\label{prop:integrality}
Under condition~(3) of Theorem~\ref{thm:main}, $q$ is integral on $L$.
\end{proposition}
\begin{proof}
Suppose that $q$ is not integral. By Lemma~\ref{lem:minheight} write $q=\sqrt p\,q_0$, $\mu=\sqrt p$ with $\min_{a\ne0}q_0(a)=1$. Choose $e\in L$ with $q_0(e)=1$ and put $w=\iota(e)$. Then $pw\in L$, $H(w)=\mu$, $q(w)=1/\mu$ and $q_0(w)=1/p$. Also $w\in P$, since a smaller nonzero remainder $w-b$, $b\in L$, would have an inverse of height $q(w-b)H(w)<1$ by~\eqref{eq:Hlaw}.

First let $p=2$. Put $\lambda=\sqrt\mu$ and $R=1/(\mu-1)$. The inequality $\mu q(a+w)\le q(a)$ is equivalent to
\begin{equation*}
 |a-c|\le R,\qquad c=-\frac{\mu w}{\mu-1}.
\end{equation*}
Let $u=w/|w|$ and $b=c-(R-\lambda)u$. Since $R>\lambda$, by~\eqref{eq:E-mu} there is $a\in L$ with $|a-b|\le\lambda$ and hence $|a-c|\le R$. Furthermore,
\begin{equation*}
 |a+w|\ge\frac{1}{\lambda(\lambda-1)}-2\lambda>\frac2\lambda.
\end{equation*}
The last inequality is equivalent to $\lambda<(1+\sqrt2)/2$, which follows from the strict arithmetic-geometric mean inequality. Thus $a\ne0$ and $\iota(a+w)$ belongs to the open ball of radius $\lambda/2$. The consequence of Lemma~\ref{lem:local} for $r=\theta w$, with $\theta$ tending to one, contradicts condition~(3).

For $p=3$, take $a=-3w\in L$ and $r=\theta w$, with rational $\theta<1$ tending to one. Then $\iota(a+r)=-e/(3-\theta)$ lies strictly inside the ball of radius $\sqrt\mu/2$. It tends to $s=-e/2$, of height at most $4$, whereas $H(\iota(a))=q(a)=3\sqrt3>4$. Here $H(e/2)\le4$ because its denominator lattice contains $2\Z^N$. Since $s\ne\iota(a)$, the inequality in~\eqref{eq:first} fails for $C_1=\iota(a)$ when $\theta$ is sufficiently close to one.

It remains to consider $p\ge5$. Since $2$ is coprime to $p$, the rational matrix $2w$ has height $\mu$. By Lemma~\ref{lem:minheight}, write $2w=a+w_2$ with $a\in L$, $w_2=\iota(f)$ and $q_0(f)=1$. We have $q_0(w)=q_0(w_2)=1/p$ and $a\ne0$. The triangle inequality gives $1\le q_0(a)\le9/p$, leaving only $p=5,7$, and $q_0(a)=1$. Polarization gives $pB_0(w,w_2)=(5-p)/2$, where $B_0$ is the bilinear form associated with $q_0$ by the same convention as $B$.

If $p=5$, then $v=w_2-w$ has $q_0(v)=2/p$ and $H(v)=H(w)=\sqrt p$ because $v\equiv w\pmod L$. Hence $H(\iota(v))=2$, contradicting minimality of $\mu=\sqrt5$.

For $p=7$, put $b=w+3w_2\in L$. The relations above give $q_0(a)=q_0(b)=1$, $B_0(a,b)=-1$ and $w=(3a+b)/7$. Set
\begin{equation*}
 A=a+2b,\qquad z=w-a-b,\qquad v=-\frac{a+2b}{3}.
\end{equation*}
Then $H(z)=\sqrt7$ and, evaluating the form $x^2+y^2-xy$ in the basis $a,b$, we obtain
\begin{equation*}
 q_0(A)=3,\quad q_0(A+z)=1,\quad q_0(v)=\frac13,\quad q_0(v-z)=\frac1{21},\quad q_0(A+v)=\frac43.
\end{equation*}
We verify that $v\in P$. For $u\in L$ with $q_0(u)=1$, the number $B_0(v,u)$ is a multiple of $1/3$ and has absolute value at most $2/\sqrt3<4/3$, hence at most one. For $q_0(u)\ge2$ the required inequality follows from Cauchy--Schwarz. Also $q_0(\iota(A+v))=3/28<1/4$, so $\iota(A+v)\in\operatorname{int}P$. Both inequalities of Lemma~\ref{lem:local} are strict for $A,z,v$, since $\sqrt7<3$ and $3/21<1/3$. Taking $r=\theta v$ with rational $0<\theta<1$ sufficiently close to one preserves these inequalities and gives $r,\iota(A+r)\in\operatorname{int}P$. This contradicts condition~(3).
\end{proof}

\begin{proposition}\label{prop:J}
Under condition~(3) of Theorem~\ref{thm:main}, $J(L)=L$ and $E(q)\le1$.
\end{proposition}
\begin{proof}
The rank-one case of the lattice assertion is immediate. Suppose $\dim V\ge2$, so that $N$ is even. For primitive integral $q$, the adjugate identity
\begin{equation}\label{eq:adj}
 \adj(X)=\pm q(X)^{N/2-1}JX
\end{equation}
and Gauss's lemma, applied entry by entry in an integral basis of $L$, show that the coefficients of the linear forms in $JX$ are integers. Hence $J(L)\subset L$, and equality follows from $J^2=I$.

If $q$ is imprimitive, Proposition~\ref{prop:integrality} and Lemma~\ref{lem:minheight} give $q=pq_0$ with $\min_{a\ne0}q_0(a)=1$. For any $e\in L$ with $q_0(e)=1$, we have $Je=p\iota(e)\in L$ and $\rank_{\F_p}(e)=N/2$, by the Smith invariants in the proof of Lemma~\ref{lem:minheight}.

For any $A\in L\setminus pL$, the matrix $A/p$ has height $p^{2\rank_{\F_p}(A)/N}$, which is at least $p$. Therefore $\rank_{\F_p}(A)\ge N/2$. If $q_0(A)\equiv0\pmod p$, equality is impossible. Indeed, if $H(A/p)=p$, Lemma~\ref{lem:minheight} gives $A/p\equiv\iota(f)\pmod L$ for some $f$ with $q_0(f)=1$. Thus $A\equiv Jf\pmod{pL}$ and $q_0(A)\equiv q_0(Jf)=1\pmod p$, a contradiction.

By~\eqref{eq:adj} and primitivity of $q_0$, the coefficients of $J$ have denominators that are powers of $p$. Suppose that $Jb\notin L$ for some $b\in L$, and let $k\ge1$ be least such that $U=p^kJb\in L$. Then $U\notin pL$ and $q_0(U)=p^{2k}q_0(b)\equiv0\pmod p$, so $\rank_{\F_p}(U)>N/2$. Polarizing $X(JX)=q(X)I$ gives $eJb+bJe=pB_0(e,b)I$. Multiplying by $p^k$ and reducing modulo $p$ gives $eU=0$ over $\F_p$. Since $\rank_{\F_p}(e)=N/2$, this contradicts the rank bound on $U$. Here the equality $L=V\cap M_N(\Z)$ ensures that reduction modulo $pL$ agrees with entrywise reduction modulo $p$. Thus $J(L)=L$.

Since $J$ preserves $q$ and $L$, it preserves $P$. If $E(q)>1$, choose rational $r\in\operatorname{int}P$ with $q(r)>1$. Then $\iota(r)=Jr/q(r)$ also belongs to $\operatorname{int}P$. The first two partial quotients of $r$ are both zero, so $C_1$ is undefined, contrary to condition~(3). Hence $E(q)\le1$.
\end{proof}

\section{Integral lattice classification}\label{sec:negative}
We continue to assume condition~(3) of Theorem~\ref{thm:main}. By Propositions~\ref{prop:integrality} and~\ref{prop:J}, the form $q$ is integral, $J$ preserves $L$, and $E(q)\le1$.

\begin{lemma}\label{lem:short}
The lattice $L$ is generated by its vectors $v$ with $q(v)\le3$. For every $v\in L$ with $q(v)=4$, there is $e\in L$ with $q(e)=1$ and $|B(v,e)|\ge3$. Moreover, if $m=\dim V$, then
\begin{equation}\label{eq:coverlower}
 E(q)\ge\frac{m\mu}{2(m+1)}.
\end{equation}
\end{lemma}
\begin{proof}
We use an argument of Nebe~\cite[Lemma~1]{Nebe}, with an additional step for $E(q)=1$. Let $v\in L$ have $q(v)=4$. If $v=2e$ for some $e\in L$, then $q(e)=1$ and $B(v,e)=4$. Otherwise, suppose $v$ is a shortest vector in its class modulo $2L$. Then $w=v/2\in P$, $q(w)=1$ and $\iota(w)=Jw\in P$. Take $a=v$ and $r=-\theta w$ for rational $0<\theta<1$. Both $r$ and $\iota(a+r)=Jw/(2-\theta)$ belong to the interior of $P$. The rational point $\iota(w)$ has height $H(w)\le4=q(a)$, and $\iota(a+r)$ tends to $\iota(w)\ne\iota(a)$ as $\theta$ tends to one. This violates condition~(3). Hence there exists a vector $w_0\equiv v\pmod{2L}$ with $0<q(w_0)<4$. Integrality gives $q(w_0)\equiv q(v)\pmod2$, so $q(w_0)=2$. Changing its sign if necessary, we may assume $B(v,w_0)\ge0$. Since $q(v-w_0)=6-B(v,w_0)$ is divisible by four and $B(v,w_0)\le2\sqrt8<6$, we have $B(v,w_0)=2$. Thus $e=(v-w_0)/2$ satisfies $q(e)=1$ and $B(v,e)=3$.

The bound $E(q)\le1$ implies that $L$ is generated by the vectors $v$ with $q(v)\le4$. Otherwise choose a shortest vector $v$ outside the sublattice generated by them. Then $q(v)>4$, and we can choose $u\in L$ with $|v/2-u|\le1$. Both $|u|$ and $|v-u|$ are at most $|v|/2+1<|v|$, a contradiction since $v=u+(v-u)$. By the preceding paragraph, every vector $v$ with $q(v)=4$ is a sum of vectors with $q$-values at most two. The first assertion follows.

At a vertex $x$ of $P$ there are at least $m+1$ distinct nearest lattice points $v_0,\ldots,v_m$, including zero, since $m$ linearly independent Voronoi inequalities are equalities there. Their pairwise squared distances are at least $\mu$. The identity
\begin{equation*}
 \sum_{i<j}q(v_i-v_j)=(m+1)\sum_{i=0}^m q(v_i-x)-q\left(\sum_{i=0}^m(v_i-x)\right)
\end{equation*}
now gives~\eqref{eq:coverlower}, because the left side is at least $m(m+1)\mu/2$ and the right side is at most $(m+1)^2E(q)$.
\end{proof}

We call the vectors $e\in L$ with $q(e)=1$ roots, and write $R$ for the sublattice they generate. The reflection $x\mapsto x-B(x,e)e$ preserves $L$. In particular the roots form a simply laced root system on their span.

We will often apply Lemma~\ref{lem:local} with $w=p/2$, where $a,p\in L\setminus\{0\}$ and $2a+p\ne0$. In this case $H(w)\le4$. If $q(p)$ is even, then $p(Jp)=q(p)I$ gives
\begin{equation*}
 \rank_{\F_2}(p)+\rank_{\F_2}(Jp)\le N.
\end{equation*}
Consequently at least one of $H(p/2)$ and $H(Jp/2)$ is at most two. We may apply $J$ simultaneously to $a,p,r$ if necessary, since it preserves $L$ and $P$ and commutes with inversion. Substituting $w=p/2$ in Lemma~\ref{lem:local}, we see that condition~(3) fails if there exist such $a,p$ and a nonzero rational $r\in\operatorname{int}P$ with $\iota(a+r)\in\operatorname{int}P$ and
\begin{equation}\label{eq:half-test}
 q(2a+p)\le\gcd(2,q(p))q(a),\qquad q(a)q(2r-p)<q(2a+p)q(r).
\end{equation}

\begin{lemma}\label{lem:forbidden}
There do not exist $e,f\in L$ with $q(e)=1$, $q(f)=2$ and $|B(e,f)|=1$.
\end{lemma}
\begin{proof}
Changing a sign if necessary, assume $B(e,f)=1$. Take $a=-2f$, $p=e+f$, $r=3p/10$. Then $q(a)=8$, $q(p)=4$, $q(2a+p)=16$, $q(r)=9/25$ and $q(a+r)=134/25$. The difference of the two sides of the second inequality in~\eqref{eq:half-test} is $-16/25$. For any $u\in L$ with $q(u)\ge2$, Cauchy--Schwarz gives $|B(r,u)|<q(u)$. For a root $u$, the integer $B(p,u)$ has absolute value at most four. Equality would imply $p=\pm2u$, impossible since $B(p,e)=3$. Hence $|B(r,u)|\le9/10<1$. Thus $r\in\operatorname{int}P$. Also $q(\iota(a+r))<1/4$, so $\iota(a+r)\in\operatorname{int}P$. Both inequalities in~\eqref{eq:half-test} hold, a contradiction.
\end{proof}

\subsection{Lattices without roots}
Suppose that $L$ has rank $m\ge2$ and contains no roots. By~\eqref{eq:coverlower}, either $\mu=2$ or $\mu=3$, $m=2$, $E(q)=1$. In the latter case equality in the proof of~\eqref{eq:coverlower} gives three nearest points of pairwise squared distance three. Their differences generate a sublattice with form $3(x^2+xy+y^2)$, whose Euclidean minimum is one. Indeed, the hexagon defined by $|2x+y|,|x+2y|,|x-y|\le1$ has vertices at which $x^2+xy+y^2=1/3$. The Voronoi cell is contained in this hexagon, and the vertex $(1/3,1/3)$ satisfies all the Voronoi inequalities by Cauchy--Schwarz for the vectors with $x^2+xy+y^2\ge2$ and by direct evaluation for the six shortest vectors. If $L$ properly contained the sublattice, a point outside it would differ from a point of the sublattice by a nonzero vector $v$ with $q(v)\le1$, contrary to $\mu=3$. Thus $L=\Z e+\Z f$, with $q(e)=q(f)=B(e,f)=3$.

We exclude this lattice by taking $w=(e+f)/3$, $a=-e$ and $r=\theta w$ for rational $0<\theta<1$. Since $(e+f)J(e+f)=9I$, reduction modulo three shows that the sum of the ranks of $e+f$ and $J(e+f)$ is at most $N$. After applying $J$ simultaneously to $e,f$ if necessary, we have $H(w)\le3$. We have $q(w)=q(a+w)=1$, so $H(\iota(a+w))\le3=q(a)$. The point $w$ is in $P$. With $D=3-3\theta+\theta^2$, the radial inverse $(a+r)/D$ satisfies $q((a+r)/D)=1/D<1$. The absolute values of its pairings with $e,f,e-f$ are, respectively,
\begin{equation*}
 \frac{6-3\theta}{D},\qquad\frac{3(1-\theta)}D,\qquad\frac3D,
\end{equation*}
all strictly less than three. These are the shortest directions, and the remaining Voronoi inequalities follow from Cauchy--Schwarz. Applying $J$ preserves $P$, so both $r$ and $\iota(a+r)$ belong to its interior. As $\theta$ tends to one, $\iota(a+r)$ tends to $\iota(a+w)\ne\iota(a)$, contradicting Lemma~\ref{lem:local}.

Now suppose $\mu=2$. Lemma~\ref{lem:short} excludes vectors $v$ with $q(v)=4$. If there is a vector $a$ with $q(a)=5$, then for every nonzero $u\in L$,
\begin{equation}\label{eq:five}
 \frac{|B(a,u)|}{q(u)}<\frac83.
\end{equation}
For $q(u)\ge3$ this follows from Cauchy--Schwarz, while for $q(u)=2$ the integer pairing has absolute value at most six. Equality would make $a\mp u$ a root, so $|B(a,u)|\le5$. Take $r=-3a/8$. By~\eqref{eq:five}, both $r$ and the radial inverse $8a/25$ of $a+r$ belong to the interior of $P$. The convergent $\iota(a)=Ja/5$ is farther from the input $8Ja/25$ than $2Ja/5=\iota(a/2)$, and the latter has height at most $4q(a/2)=5$. This contradicts condition~(3).

We may therefore assume that no vector has $q$-value four or five. If $e,f$ are independent vectors with $q(e)=q(f)=2$, then $|B(e,f)|\le3$. Pairings of absolute value zero, one or three give, by taking $e\pm f$, a vector with $q$-value four, five or one. Changing signs if necessary, we have $B(e,f)=2$. Otherwise the vectors $u$ with $q(u)=2$ consist of a single pair $\pm e$. Since $L$ is generated by vectors with $q(u)\le3$, there is an independent vector $f$ with $q(f)=3$. Now $|B(e,f)|=2$, since the possibilities $0,1,3,4$ for $|B(e,f)|$ would give an excluded vector by taking $e\pm f$. Changing the sign of $f$ if necessary, we have $B(e,f)=2$ in both cases.

For the two possibilities we choose $a,p,v$ in the coordinates of $e,f$ as follows.
\begin{equation}\label{eq:rootless-table}
\begin{array}{c|c|c|c}
 q(xe+yf)&a&p&v\\ \hline
 2x^2+2xy+2y^2&(2,-2)&(-2,1)&p/3\\
 2x^2+2xy+3y^2&(2,-1)&(-2,1)&(-7/10,2/5)
\end{array}
\end{equation}
In both cases put $r=19v/20$. We first show that $v\in P$, using the inequalities for all of $L$.

In the first case $q(p)=6$. For $q(u)=2$ we have $|B(p,u)|\le\lfloor2\sqrt{12}\rfloor=6$. For larger $q(u)$, Cauchy--Schwarz gives $|B(p/3,u)|\le q(u)$. Hence $v\in P$. In the second case $q(v)=9/10$, $B(v,e)=-2$ and $B(v,f)=1$. The only vectors of $q$-value two are $\pm e$. For any $g$ with $q(g)=3$, $|B(e,g)|\le2$ by the same exclusions as above. If $g\ne\pm f$, then $|B(f,g)|\le4$, since a pairing of absolute value five would give a root. Hence $|B(v,g)|\le(7/10)2+(2/5)4=3$. For $q(g)\ge4$ Cauchy--Schwarz suffices. Thus $v\in P$ in this case as well.

For the second inequality in~\eqref{eq:half-test} write
\begin{equation*}
 \Delta=q(a)q(2r-p)-q(2a+p)q(r).
\end{equation*}
Direct evaluation gives
\begin{equation*}
\begin{array}{c|rrrrc}
 &q(a)&q(p)&q(2a+p)&q(a+r)&\Delta\\ \hline
 \text{first row}&8&6&14&2881/600&-197/100\\
 \text{second row}&7&7&7&12249/4000&-1771/4000
\end{array}
\end{equation*}
In particular $q(\iota(a+r))<1/2$, so $\iota(a+r)\in\operatorname{int}P$. Since $v\in P$ and $r=19v/20$, we also have $r\in\operatorname{int}P$. Both rows satisfy~\eqref{eq:half-test}, which contradicts condition~(3). Thus $L$ must contain a root if $m\ge2$.

\subsection{Lattices containing roots}
Suppose that $f\in L\setminus R$ satisfies $q(f)=2$. Then $f$ is orthogonal to every root $e$. In fact $|B(e,f)|\le2$, equality would make $f\mp e$ a root, and $|B(e,f)|=1$ is excluded by Lemma~\ref{lem:forbidden}. Choose a root $e$. In the coordinates of the orthogonal pair, $q(xe+yf)=x^2+2y^2$. Take
\begin{equation}\label{eq:orth-template}
 a=e+2f,\qquad p=-2e-f,\qquad v=-\frac{e+f}{2},\qquad r=\frac{19}{20}v.
\end{equation}
We show that $v\in P$. For each root $u$, we have $|B(v,u)|\le1$. For a vector $g$ with $q(g)=2$ and $g\notin R$, use $B(e,g)=0$ and $|B(f,g)|\le4$. If $g\in R$ instead, then $B(f,g)=0$ and $|B(e,g)|\le2$. For $q(g)\ge3$, Cauchy--Schwarz applies because $q(v)=3/4$. Thus $r\in\operatorname{int}P$. Here $q(a)=9$, $q(p)=6$, $q(2a+p)=18$, $q(a+r)=7883/1600$ and $\Delta=-1773/800$. In particular $q(\iota(a+r))<1/4$ and both inequalities in~\eqref{eq:half-test} hold, a contradiction. Hence every vector $g$ with $q(g)=2$ belongs to $R$.

The same choice~\eqref{eq:orth-template} applies if $R$ is an orthogonal sum of at least three copies of $A_1$. For three orthogonal roots $e_1,e_2,e_3$ take $e=e_1$ and $f=e_2+e_3$. Every root has pairing with $v$ of absolute value at most one. Every vector $g$ with $q(g)=2$ belongs to $R$ and is a sum of two signed distinct roots, so $|B(v,g)|\le2$. All other Voronoi inequalities follow as before. Thus this orthogonal sum cannot occur.

Suppose next that $f\in L\setminus R$ has $q(f)=3$. For every root $e$, $|B(e,f)|\le1$, because any larger pairing would give $f\mp e\notin R$ with $q(f\mp e)=1$ or $2$. If $B(e,f)=0$, then $q(e+f)=4$. Lemma~\ref{lem:short} would give a root $u$ with $|B(e+f,u)|\ge3$. Since $|B(f,u)|\le1$, we would have $|B(e,u)|=2$, so $u=\pm e$, which contradicts $B(e,f)=0$. Consequently $|B(e,f)|=1$ for every root $e$. Independent nonorthogonal roots, oriented so their pairings with $f$ are both one, have a sum or difference which is another root whose pairing with $f$ is two or zero. Hence the roots are mutually orthogonal apart from signs. The preceding paragraph shows that $R=A_1$ or $A_1\oplus A_1$.

Choose a root $e$ with $B(e,f)=1$. In the pair coordinates, $q(xe+yf)=x^2+xy+3y^2$. Use
\begin{equation*}
 a=2e-f,\qquad p=-a,\qquad v=\frac{-8e+5f}{11},\qquad r=\frac67v.
\end{equation*}
We have $q(v)=9/11$, $B(v,e)=-1$ and $B(v,f)=2$. Roots other than $\pm e$ are orthogonal to $e$ and satisfy $|B(f,u)|=1$. Every vector $g$ with $q(g)=2$ is a sum of two signed orthogonal roots. Thus all the corresponding Voronoi inequalities hold. If $q(g)=3$, then $g\notin R$ and $|B(e,g)|\le1$. Unless $g=\pm f$, we have $|B(f,g)|\le5$, so $|B(v,g)|\le(8+25)/11=3$. For $q(g)\ge4$, Cauchy--Schwarz suffices. Therefore $v\in P$ and $r\in\operatorname{int}P$.

For~\eqref{eq:half-test} we have $q(a)=q(p)=q(2a+p)=5$, $q(r)=324/539$, $q(a+r)=1171/539$ and $\Delta=-145/539$. It remains to show that $\iota(a+r)\in\operatorname{int}P$. Since $q(\iota(a+r))<1/2$, it suffices to check the Voronoi inequalities for the roots. For $e$ we have $|B(a+r,e)|=15/7<1171/539$. For any root other than $\pm e$, we have $|B(a+r,u)|=|-1+30/77|<1$. Dividing by $q(a+r)$ and applying $J$ gives strict inequalities for the inverse as well. Hence~\eqref{eq:half-test} gives a contradiction.

By Lemma~\ref{lem:short}, $L=R$. Choose a linear functional nonzero on every root, and call roots on its positive side positive. The positive roots not expressible as a sum of two positive roots generate all roots, by induction on the finitely many positive functional values. Distinct such simple roots have pairings zero or $-1$, since a positive pairing would make their difference a root and decompose one of them. They are linearly independent. Indeed, a dependence would give equal nonnegative combinations of disjoint sets of simple roots. Their mutual pairing is nonpositive, whereas the squared norm of the common vector is positive. A nonempty nonnegative combination cannot vanish by the choice of functional.

Join two simple roots by an edge if their pairing is $-1$. There are no cycles, since the sum of the roots of a cycle would have nonpositive $q$-value. A vertex cannot have four neighbors, since twice that root plus four neighboring roots would have $q$-value zero. If a component contains a path of three edges, the first two roots and the last root give two nonorthogonal roots and one orthogonal to both. The sum of one of the first two and the orthogonal root has $q$-value two and pairing of absolute value one with the other, contrary to Lemma~\ref{lem:forbidden}. A connected tree with maximum degree at most three and no path of three edges is a single vertex, a single edge, a path of two edges, or a three-leaf star. These are the diagrams of $A_1,A_2,A_3,D_4$. If a component has an edge and there is another component, that edge and a root of the other component give the same forbidden pair. An orthogonal sum of at least three copies of $A_1$ has already been excluded. Thus the only possibilities are $A_1,A_1\oplus A_1,A_2,A_3,D_4$.

If $m=1$, integrality and $E(q)\le1$ give $q(x)=kx^2$ with $k\in\{1,2,3,4\}$. The case $k=4$ was excluded in the proof of Lemma~\ref{lem:short}, since a generator with $q$-value four is shortest in its nonzero class modulo $2L$. Consequently $k=1,2,3$. This completes the proof that condition~(3) implies condition~(4) of Theorem~\ref{thm:main}.

\section{The best approximation property}\label{sec:positive}
We now prove that condition~(4) implies condition~(1) of Theorem~\ref{thm:main}. For the five primitive forms in~\eqref{eq:seven}, the adjugate argument in Proposition~\ref{prop:J} gives $J(L)=L$. For $2x^2$ and $3x^2$ this follows from the rank-one assertion in Proposition~\ref{prop:structure}. Their Euclidean minima are less than one, as seen from the Voronoi cells below.

Applying $J^n$ to the complete quotient and partial quotient at index $n$, we reduce the algorithm to radial inversion
\begin{equation}\label{eq:radial}
 \iota_0(x)=\frac{x}{q(x)}.
\end{equation}
Indeed, $J^n$ preserves $q$ and $L$, and the transformed complete quotients satisfy the recurrence with~\eqref{eq:radial}. Evaluating the continued fractions backwards shows that the transformed and original convergents coincide. This holds for any choice of nearest lattice points, including ties. By~\eqref{eq:Hh} we have $H=h$, so we may work with the radial inversion and the height $h$.

\subsection{A sufficient condition for best approximations}
We use the integral quadratic form in $m+2$ variables
\begin{equation}\label{eq:lorentz}
 \mathcal Q(A,p,C)=q(p)-AC.
\end{equation}
The transformations corresponding to translations and radial inversion are
\begin{align*}
 T_a(A,p,C)&=(A,p+Aa,C+B(p,a)+Aq(a)),\\
 K(A,p,C)&=(C,p,A).
\end{align*}
Both are integral automorphisms preserving $\mathcal Q$. For a rational point $s$, the vector $w_s=h(s)(1,s,q(s))$ is a primitive integral vector with $\mathcal Q(w_s)=0$. Put $w_0=(1,0,0)$. For the radial continued fraction with partial quotients $a_0,\ldots,a_n$ the product
\begin{equation*}
 G_n=T_{a_0}KT_{a_1}K\cdots KT_{a_n}
\end{equation*}
sends $w_0$ to $w_{c_n}$, where $c_n$ is the convergent. Indeed, both transformations preserve primitivity and send vectors of the form $k(1,y,q(y))$, $k>0$, to vectors of the same form whenever the corresponding continued fraction is finite. The same product sends $(1,r_n,q(r_n))$ to a positive multiple of $(1,x,q(x))$, where $r_n=x_n-a_n$ and $x=x_0$.

Suppose that there is a rational point $s$ with $h(s)\le h(c_n)$ and $h(s)q(x-s)<h(c_n)q(x-c_n)$. Set $U_n=G_n^{-1}w_s-w_0=(A,p,C)$. Preservation of~\eqref{eq:lorentz} gives
\begin{equation}\label{eq:initialstate}
 t=\mathcal Q(U_n)=h(s)h(c_n)q(s-c_n)>0,\qquad C=t.
\end{equation}
Here $t$ is a positive integer. The polarization of $\mathcal Q$ pairs $(1,y,q(y))$ with $(A,p,C)$ to give the negative of
\begin{equation*}
 F(y)=Aq(y)-B(p,y)+C.
\end{equation*}
The assumed inequality gives $F(r_n)<0$. Indeed, the polarization of $\mathcal Q$ evaluated on $(1,x,q(x))$ and $w_s-w_{c_n}$ is $h(c_n)q(x-c_n)-h(s)q(x-s)>0$, and $G_n$ preserves this polarization.

We next apply the inverse of each remainder step, from $r_i$ to $r_{i-1}$, for $i=n,\ldots,1$. The map $T_{-a_i}K$ takes the preceding remainder to $r_i$ in projective coordinates. Its inverse $KT_{a_i}$ sends $(A,p,C)$ to
\begin{equation}\label{eq:transition}
 (A',p',C')=(Aq(a_i)+B(p,a_i)+C,p+Aa_i,A).
\end{equation}
It preserves $\mathcal Q=t$, and the inequality $F(r_i)<0$ becomes the corresponding inequality at $r_{i-1}$, since the scaling factor is positive. After these steps the first coordinate equals $h(s)-h(c_n)\le0$, as the remaining translation $T_{a_0}$ leaves that coordinate unchanged.

Consequently, a sufficient condition for every convergent to be a best approximation of the second kind is the following. For all integral $(A,p,C)$ with $t=q(p)-AC>0$ and $C\ge t$, the existence of $y\in P$ with $Aq(y)-B(p,y)+C<0$ implies $A\ge t$. Indeed, the initial value of $C$ in~\eqref{eq:initialstate} is $t$, and~\eqref{eq:transition} gives $C'=A\ge t$ at every step. This contradicts the inequality for the final first coordinate.

\begin{lemma}\label{lem:D4}
Let
\begin{equation*}
 D_4=\{p\in\Z^4:p_1+p_2+p_3+p_4\equiv0\pmod2\},\qquad q(p)=\frac12\sum_{i=1}^4p_i^2.
\end{equation*}
Suppose $A,C\in\Z$, $p\in D_4$, $t=q(p)-AC>0$ and $C\ge t$. If $Aq(y)-B(p,y)+C<0$ for some $y$ in the Voronoi cell of $D_4$, then $A\ge t$.
\end{lemma}
\begin{proof}
The Voronoi cell is
\begin{equation}\label{eq:Dcell}
 P=\{y\in\R^4: |y_i|+|y_j|\le1\text{ for }i\ne j\}.
\end{equation}
Indeed, the inequalities come from the roots, and for $p\in D_4$ the maximum of $B(p,y)=p\cdot y$ on this polytope is
\begin{equation*}
 \max\left(\max_i |p_i|,\ \frac12\sum_i |p_i|\right)\le\frac12\sum_i p_i^2.
\end{equation*}
To verify the maximum formula, take a coordinate of $y$ with largest absolute value. If it is at most $1/2$, the bound $\frac12\sum_i|p_i|$ follows. Otherwise the other coordinates have absolute value at most one minus the largest. Maximizing the resulting linear bound gives the maximum of the two bounds displayed above. The bounds are attained at a signed coordinate vector and at a vector with each coordinate equal to $\pm1/2$, respectively. The argument for the maximum is valid for any $p\in\R^4$, so these points are the vertices of $P$. All have $q$-value $1/2$, giving $E(q)=1/2$, and their pairings with $p\in D_4$ are integers.

If $A\le0$, then the Voronoi inequalities imply
\begin{equation*}
 Aq(y)-B(p,y)+C\ge A/2+C-q(p)=C-t+A(1/2-C)\ge0.
\end{equation*}
Suppose now that $1\le A<t\le C$. Since $q(p)=AC+t>A^2/2$, Cauchy--Schwarz and minimization over $0\le |y|\le1/\sqrt2$ give
\begin{equation*}
 Aq(y)-B(p,y)+C\ge C+A/2-\sqrt{2(AC+t)}.
\end{equation*}
Negativity requires $(2C-A)^2<8t$. If $C\ge t+1$ or $A\le t-2$, the left side is at least $(t+2)^2\ge8t$. Hence $C=t$, $A=t-1$ and $2\le t\le5$, so $q(p)=t^2$. Put $M=\max_{y\in P}B(p,y)$. Since the vertices have integral pairings with $p$, we have $M\in\Z$ and $M\le\lfloor\sqrt2\,t\rfloor$. For $s=|y|\le1/\sqrt2$,
\begin{equation*}
 B(p,y)-(t-1)s^2\le\min(M,2ts)-(t-1)s^2.
\end{equation*}
The expression on the right increases up to $s=M/(2t)$ and decreases thereafter. Consequently
\begin{equation*}
 F(y)\ge t-M+\frac{(t-1)M^2}{4t^2}.
\end{equation*}
The lower bound decreases as a function of $M$ in the range $0\le M\le\sqrt2\,t$. It is positive for $(t,M)=(2,2),(3,3),(4,5),(5,6)$.

Thus only $(t,M)=(3,4),(5,7)$ remain. A symmetry of $D_4$ carries a maximizing vertex to the first coordinate vector $e_1$. Indeed, signed permutations and the orthogonal Hadamard matrix
\begin{equation*}
 \frac12\begin{pmatrix}1&1&1&1\\1&1&-1&-1\\1&-1&1&-1\\1&-1&-1&1\end{pmatrix}
\end{equation*}
preserve $D_4$ and act transitively on the vertices of $P$. Now $p_1=4$ for $t=3$ and $p_1=7$ for $t=5$. The sums of squares of the remaining coordinates are two and one, respectively. Put $g=p-(t-1)e_1$. In both cases $g_1\ge\sum_{j>1}|g_j|$. By~\eqref{eq:Dcell}, $g\cdot y\le g_1$ on $P$. The concave function $B(p,y)-(t-1)q(y)$ has gradient $g$ at $e_1$, so its maximum is attained there. Its value is $p_1-(t-1)/2=t$. Thus $F(y)\ge0$ in these cases as well.
\end{proof}

It follows that the convergents for $D_4$ are best approximations of the second kind. The sufficient condition also holds for any sublattice of $D_4$ whose Voronoi cell in its span is contained in the cell~\eqref{eq:Dcell}, since the vectors $p$ and $y$ in Lemma~\ref{lem:D4} can be restricted to that subspace. This includes the following five lattices, with $q$ always equal to half the squared Euclidean norm.
\begin{itemize}
\item $D_3$ and $D_2$, embedded in the first three and two coordinates, respectively. Their Voronoi cells satisfy~\eqref{eq:Dcell}, and they have types $A_3$ and $A_1\oplus A_1$.
\item $A_2$ in the first three coordinates with coordinate sum zero and fourth coordinate zero. Its Voronoi cell is given by $\max y_i-\min y_i\le1$ in the first three coordinates. The zero sum then implies $|y_i|+|y_j|\le1$ for any distinct $i,j$.
\item The lines generated by $(1,1,0,0)$ and $(2,0,0,0)$, with forms $x^2$ and $2x^2$. The images of the segment $[-1/2,1/2]$ are contained in~\eqref{eq:Dcell}.
\end{itemize}
In each case the indicated Voronoi cell gives $E(q)\le1/2$, and the convergents are best approximations of the second kind by Lemma~\ref{lem:D4} and the preceding criterion.

\subsection{The form \texorpdfstring{$3x^2$}{3x squared}}
For $q(x)=3x^2$, the sufficient condition above does not hold. For example, take $(A,p,C)=(2,2,4)$, so that $t=4$ and $F(1/2)=-1/2$. We give a separate scalar argument.

Put $\lambda=\sqrt3$ and $u=\lambda x$. In the $u$ coordinate the radial algorithm uses ordinary reciprocal inversion and partial quotients $\lambda a_n$, where $a_n\in\Z$. Let $u_n$ be the complete quotients, $r_n=u_n-\lambda a_n$ the remainders and $p_n/q_n$ the convergents in the $u$ coordinate. Thus $|r_n|\le\lambda/2$ and $c_n=p_n/(\lambda q_n)$ in the $x$ coordinate. The Euclidean minimum is $3/4$, so Theorem~\ref{thm:convergence} applies.

Put $\theta_n=q_{n-1}/q_n$ and $\beta=(\lambda-1)/2=1/(\lambda+1)$. For $n\ge1$, the integer $a_n$ is nonzero and has the sign of $r_{n-1}$, because $|u_n|\ge2/\lambda>\lambda/2$. If $|a_n|=1$ and $r_na_n<0$, then $|r_n|\le\lambda-2/\lambda=1/\lambda$. In particular, for $n\ge1$, if $a_n,a_{n+1}$ are opposite in sign and both have absolute value one, then $r_{n+1}a_{n+1}\ge0$. Indeed, $|r_n|\le1/\lambda$ in this case, and hence $|u_{n+1}|\ge\lambda$.

The recurrence $\theta_n=1/(\lambda a_n+\theta_{n-1})$, $\theta_0=0$, gives by induction
\begin{equation}\label{eq:theta}
 \begin{gathered}
 |\theta_n|<1,\qquad \operatorname{sgn}\theta_n=\operatorname{sgn}a_n,\\
 r_na_n<0\quad\Longrightarrow\quad
 |\theta_n|<\begin{cases}\lambda-1,&|a_n|=1,\\ \beta,&|a_n|\ge2.\end{cases}
 \end{gathered}
\end{equation}
For consecutive partial quotients of the same sign the bound $1/(\lambda |a_n|)$ suffices. For opposite signs, the preceding remainder has sign opposite to $a_{n-1}$, and the preceding ratio is bounded by the second line of~\eqref{eq:theta}. If $|a_n|\ge2$, this gives the strict bound $1/(2\lambda-(\lambda-1))=\beta$. If $|a_n|=1$ and $r_na_n<0$, then $|a_{n-1}|\ge2$ by the preceding observation, so the bound is $1/(\lambda-\beta)=\lambda-1$. In all cases $|\theta_n|<1$, using $\lambda-(\lambda-1)=1$. The initial case follows from $\theta_1=1/(\lambda a_1)$.

For a reduced rational number $s=b/d$ with $d>0$, its height is $h(s)=d^2/\gcd(d,3)$. Represent $\lambda s=P/Q$ with $Q^2=h(s)$, taking $(P,Q)=(\lambda b,d)$ if $3\nmid d$ and $(b,d/\lambda)$ otherwise. The pairs $(p_n,q_n)$ of consecutive convergents alternate between the sets $\lambda\Z\times\Z$ and $\Z\times\lambda\Z$, and the determinant of two consecutive pairs is $\pm1$. It follows that $q_n^2=h(c_n)$. Indeed, in the first case write $(p_n,q_n)=(\lambda b,d)$. The determinant identity implies $\gcd(b,d)=1$ and $3\nmid d$. In the second case write $(p_n,q_n)=(b,\lambda d)$. It implies $\gcd(b,d)=1$ and $3\nmid b$, and $c_n=b/(3d)$ has height $3d^2$.

Express $(P,Q)$ in the basis formed by the pairs for two consecutive convergents,
\begin{equation*}
 (P,Q)=U(p_n,q_n)+W(p_{n-1},q_{n-1}).
\end{equation*}
The determinant identity and the alternating sets of pairs give $(U,W)\in\Z\times\lambda\Z$ or $(U,W)\in\lambda\Z\times\Z$. For $e_n=uq_n-p_n$ we have $e_n=-r_n e_{n-1}$. If $h(s)\le h(c_n)$ and $h(s)q(x-s)<h(c_n)q(x-c_n)$, then
\begin{equation}\label{eq:scalar-ineq}
 |U+\theta_n W|\le1,\qquad |U-W/r_n|<1.
\end{equation}
For $n=0$, the assertion follows from the nearest-integer choice, and for $r_n=0$ the error of $c_n$ is zero. If $W=0$, a nonzero $U$ has absolute value at least one, a contradiction. Changing the signs of $U,W$ simultaneously does not affect the inequalities. Reflection of the scalar continued fraction changes the signs of $r_n,\theta_n,W$ and leaves $U$ unchanged. Thus we may assume $W>0$ and $r_n>0$. Then $U>W/r_n-1>0$. If $\theta_n\ge0$, the first inequality forces $U=1$ and $W\ge\lambda$, which contradicts the second inequality because $r_n\le\lambda/2$.

If $\theta_n<0$, set $b_0=-\theta_n$. Subtracting the two comparisons in~\eqref{eq:scalar-ineq} gives $W(1/r_n-b_0)<2$. By~\eqref{eq:theta} and the sign of $r_n$, if $|a_n|=1$, then $b_0<\lambda-1$ and $r_n\le1/\lambda$. Hence $W<2$, so $W=1$ or $\lambda$. In the first case $U\ge\lambda$, giving $U-b_0W>1$. In the second $U>\lambda/r_n-1\ge2$, so $U\ge3$ and again $U-b_0W>1$. If $|a_n|\ge2$, then $b_0<\beta$ and $r_n\le\lambda/2$, giving $W<3$. The possibilities $W=1,\lambda,2$ give respectively $U\ge\lambda,2,\lambda$. Each yields $U-b_0W>1$, using $\lambda-2\beta=1$ for the last. Thus~\eqref{eq:scalar-ineq} cannot hold.

This proves the assertion for $3x^2$ and completes the proof of Theorem~\ref{thm:main}.

\begin{corollary}\label{cor:height-monotone}
In each of the seven cases the heights of successive convergents strictly increase.
\end{corollary}
\begin{proof}
By~\eqref{eq:error} the errors of the second kind strictly decrease up to termination, including the final error zero if the input is rational. If $H(C_{n+1})\le H(C_n)$, then $C_{n+1}$ would contradict the best approximation property of $C_n$.
\end{proof}

Not every best approximation is a convergent, even if the inequalities in~\eqref{eq:second} are strict for $S\ne C$. For each of the five forms having a root, choose a root $e$ in radial coordinates, take $x=te$ with $t$ irrational and $3/8<t<2/5$, and put $s=e/2$. The first two partial quotients are $0,3e$, so $c_1=e/3$. Both choices are unique, since the initial point and the next remainder have norm less than $1/2$. We have $h(s)=4$ and $h(c_1)=9$. For a different rational point $z$ with $h(z)\le4$,~\eqref{eq:sep} gives
\begin{equation*}
 \sqrt{h(z)}|x-z|\ge\frac12-2|x-s|>2|x-s|,
\end{equation*}
since $|x-s|<1/8$. Thus $s$ is a strict best approximation of the second kind. But $3t-1<1-2t$, so the error of the second kind of $c_1$ is strictly smaller than that of $s$. By~\eqref{eq:error}, $s$ cannot be a later convergent.

For $q=2x^2$ take $x=t$, $s=1/2$ and $c_1=1/4$, with $t$ irrational and $1/2-1/(4\sqrt2)<t<1/3$. The same argument applies with $h(s)=2$ and $|x-s|<1/4$. For $q=3x^2$ take $x=t$, $s=1/3$ and $c_1=1/6$, with $t$ irrational and $1/(3+\sqrt3)<t<2/9$. The rational points of height at most three have reduced denominator one or three. Among fractions of denominator three the nearest one is $1/3$, and the error of the second kind $1-3t$ is smaller than the minimum integer error $\sqrt3\,t$ by the choice of $t$. Thus $s$ is a strict best approximation of the second kind. Since $6t-1<1-3t$, its error exceeds that of $c_1$. In both cases the stated value of $c_1$ follows from the nearest-integer algorithm, and again $s$ cannot occur later.

\section{Matrix realizations and periodicity}\label{sec:examples}
\subsection{Realizations in dimensions two, three and four}
The usual matrix representation of complex multiplication identifies the Gaussian integers with the full lattice of integral matrices in a two-dimensional real matrix space. For the Eisenstein integers use multiplication in the basis $1,\omega$, where $\omega^2-\omega+1=0$ and $\operatorname{Im}\omega>0$. In these coordinates the determinant is $x^2+xy+y^2$. Both lattices occur in Theorem~\ref{thm:main}. In either Euclidean ring a reduced fraction $p/b$ has denominator lattice $bL$ and height $|b|^2$. Thus the inequality of the second kind is the usual comparison of $|bz-p|$, with $z\in\C$. For eventual periodicity of the complex expansions, see Dani~\cite{Dani}.

In dimension three consider the matrices
\begin{equation}\label{eq:A3matrix}
 M(x,y,z)=\begin{pmatrix}
 -x-y+z&0&y+z&-x+z\\
 -y&z&-x+z&-x-y+z\\
 z&-x+z&y&-x+z\\
 y-z&-y-z&-y-z&x-2z
 \end{pmatrix}.
\end{equation}
Direct multiplication gives
\begin{equation*}
 M(x,y,z)^2=(x^2+y^2+z^2+xy-xz)I_4.
\end{equation*}
Moreover $M(x,y,z)$ is integral if and only if $x,y,z\in\Z$, as is seen from the entries in the second row. The determinant form is the form for $A_3$, and inversion is radial. Thus Theorem~\ref{thm:main} applies to this space, in which the matrices need not commute.

For $D_4$ we use Hamilton's quaternion algebra. Write $\mathrm N(u)=u\bar u$ for the squared Euclidean norm of a quaternion and let
\begin{equation*}
 \mathcal O=\Z^4\cup(\Z+1/2)^4
\end{equation*}
in the coordinates with respect to $1,i,j,k$. This is the Hurwitz order. In the integral basis $i,j,k,(1+i+j+k)/2$ its norm is $x^2+y^2+z^2+t^2+xt+yt+zt$. Left multiplication by $u$ in this basis is represented by a real matrix of order four with determinant $\mathrm N(u)^2$. The matrix is integral if and only if $u\in\mathcal O$, since left multiplication applied to $1$ recovers $u$. Its inverse is left multiplication by $u^{-1}$. Thus the determinant form is $\mathrm N(u)$, and the algorithm consists of choosing a nearest Hurwitz integer and inverting the remainder.

For a rational quaternion $c$, the denominator lattice is the right ideal $\{b\in\mathcal O:cb\in\mathcal O\}$. This ideal is principal. Indeed, choose a nonzero element $b$ of the ideal with least norm. For any element $v$ of the ideal choose a nearest Hurwitz integer $a$ to $b^{-1}v$. Then $v-ba$ is in the ideal and has norm less than $\mathrm N(b)$ unless it is zero. By minimality $v=ba$. If the ideal is $b\mathcal O$, its index is $\mathrm N(b)^2$, so $H(c)=\mathrm N(b)$. In particular, if $c=ab^{-1}$ for $a,b\in\mathcal O$, $b\ne0$, then $H(c)\le\mathrm N(b)$.

The matrices $P_n,Q_n$ in~\eqref{eq:block} represent left multiplication by quaternions $p_n,b_n$. By the denominator-lattice formula in the proof of Theorem~\ref{thm:convergence}, $H(c_n)=\mathrm N(b_n)$. Applying Theorem~\ref{thm:main} to $c=ab^{-1}$ gives the following corollary.
\begin{corollary}\label{cor:quaternion}
Let $z$ be a quaternion and $p_nb_n^{-1}$ the convergents of its continued fraction with nearest Hurwitz integers as partial quotients. For all Hurwitz integers $a,b$ with $0<\mathrm N(b)\le\mathrm N(b_n)$,
\begin{equation*}
 \mathrm N(zb_n-p_n)\le \mathrm N(zb-a).
\end{equation*}
\end{corollary}
\begin{proof}
The inequality of the second kind gives
\begin{equation*}
 \mathrm N(b_n)\mathrm N(z-c_n)\le H(c)\mathrm N(z-c)\le \mathrm N(b)\mathrm N(z-c).
\end{equation*}
Now use multiplicativity of the quaternionic norm.
\end{proof}

\subsection{Periodicity}
In this subsection we fix a translation-invariant choice of nearest lattice points. Thus the partial quotient selected for $x+a$ is the one selected for $x$ plus $a$, for $a\in L$. This amounts to choosing a fundamental domain contained in the closed Voronoi cell.

By Proposition~\ref{prop:structure} and~\eqref{eq:conformal}, the translations in $L$ and inversion $\iota$ act on the one-point compactification $V\cup\{\infty\}$ as M\"obius transformations. In fact $\iota$ is the radial inversion followed by an orthogonal map for the norm $|\cdot|$. Denote the group they generate by $\Gamma$. To prove discreteness, equip the compactification with the spherical metric with length factor $1/(1+q(x))$ in finite coordinates, and put $H_*(c)=H(c)(1+q(c))$ on rational points, with $H_*(\infty)=1$. For any $g\in\Gamma$,
\begin{equation}\label{eq:spherical}
 H_*(gc)=\frac{H_*(c)}{\kappa(g,c)},
\end{equation}
where $\kappa(g,c)$ is the spherical conformal derivative. For translations this follows from $H(c+a)=H(c)$ and the length factor of the metric, and for inversion from $H(\iota(c))=q(c)H(c)$, $q(\iota(c))=1/q(c)$ and the fact that inversion is a spherical isometry. The identities also hold at zero and infinity, and the general identity follows by composition.

The rational points of bounded $H_*$ form a finite set. Indeed, $q(c)$ and the positive integer $d(c)=H(c)^{N/2}$ are bounded, and $d(c)c$ is integral. If distinct elements of $\Gamma$ tend to the identity, the images of zero, infinity and a lattice basis are rational points of bounded $H_*$ by~\eqref{eq:spherical}. They must eventually be those same points. A M\"obius transformation fixing infinity is a similarity, and one fixing zero and a basis as well is the identity. This proves discreteness.

When $E(q)<1$, the fundamental domain is contained in a closed ball of radius less than one. In Euclidean coordinates for $q$, our inversion is $(-J)\circ\iota_-$, where $\iota_-(x)=-x/q(x)$ is the Euclidean inversion used in~\cite{LVlag}. Thus the algorithm is proper and discrete in the sense of Lukyanenko and Vandehey, and their Lagrange theorem~\cite[Theorem~1.1]{LVlag} gives the following characterization.
\begin{proposition}\label{prop:lagrange}
If $E(q)<1$, an input has an eventually periodic infinite expansion if and only if it is fixed by a loxodromic element of $\Gamma$.
\end{proposition}
A loxodromic element has two fixed points on the boundary, one attracting and the other repelling.

For integral forms with $J(L)=L$, a direct arithmetic argument gives periodicity for inputs over real quadratic fields and bounds the degree of the field generated by the coordinates of a periodic point.
\begin{theorem}\label{thm:period}
Suppose $q$ is integral, $J(L)=L$ and $E(q)<1$. Write the coordinates of $x\in V$ in an integral basis of $L$.
\begin{enumerate}
\item If these coordinates belong to a real quadratic field and are not all rational, the expansion of $x$ is eventually periodic.
\item If the expansion of $x$ is infinite and eventually periodic, its coordinates generate a number field over $\Q$ of even degree at most $m+2$, where $m=\dim V$.
\end{enumerate}
\end{theorem}
\begin{proof}
Use the Lorentz form~\eqref{eq:lorentz}. Translations are represented by $T_a$, and inversion by $K_J(A,p,C)=(C,Jp,A)$. These transformations are integral automorphisms preserving $\mathcal Q$.

For the first assertion, let $K_0=\Q(\sqrt D)$ be the real quadratic field and let a prime denote conjugation in this field. Work with the remainders $r_n=x_n-a_n$ in integral coordinates. Choose a positive integer $s_0$ such that $U_0=s_0(1,r_0,q(r_0))$ has all coordinates in the ring of integers of $K_0$. Applying the integral maps $T_{-a_{n+1}}K_J$ gives
\begin{equation*}
 U_n=s_n(1,r_n,q(r_n)),\qquad U_n'=s_n'(1,r_n',q(r_n')).
\end{equation*}
The factors satisfy $s_{n+1}=s_n q(r_n)$, and the corresponding relation for $s_n'$. Both factors are positive because both remainders are nonzero and $q$ is positive definite at each real embedding. Preservation of the polarized form gives
\begin{equation}\label{eq:conjugates}
 s_ns_n'q(r_n-r_n')=M
\end{equation}
for a fixed positive real number $M$. The product $s_ns_n'$ is a positive integer. Hence $d_n=|r_n-r_n'|\le\sqrt M$, and $|r_n'|\le\rho+\sqrt M$ for $\rho=\sqrt{E(q)}<1$. By~\eqref{eq:conformal},
\begin{equation*}
 d_{n+1}=\frac{d_n}{|r_n||r_n'|}.
\end{equation*}
Choose $\varepsilon>0$ with $\rho(\rho+\varepsilon)<1$. Whenever $d_n<\varepsilon$, the distance increases by a factor at least $1/(\rho(\rho+\varepsilon))>1$. When $d_n\ge\varepsilon$, its next value is at least $\varepsilon/(\rho(\rho+\sqrt M))$. Therefore $d_n$ is bounded away from zero from some index onwards. It follows from~\eqref{eq:conjugates} that $s_ns_n'$ is bounded above as well.

The exterior products $U_n\wedge U_n'$ have bounded coordinates, since the normalized vectors and the product $s_ns_n'$ are bounded. Their coordinates are algebraic integers in $K_0$ whose conjugates are their negatives. Such numbers form a discrete subgroup of $\R$ of rank one. Thus only finitely many exterior products occur. Each is nonzero and determines a plane containing two distinct null lines of $\mathcal Q$. The restriction of $\mathcal Q$ to this plane is indefinite and has exactly these two null lines. Since a line containing $(1,r,q(r))$ determines $r$ uniquely, only finitely many remainders can occur. The fixed rule for choosing nearest lattice points then implies eventual periodicity.

For the second assertion, first suppose that the expansion is purely periodic, with period $a_0,\ldots,a_{\ell-1}$. By Theorem~\ref{thm:convergence} applied to each suffix, the complete quotients are periodic as well. The integral isometry of $\mathcal Q$
\begin{equation*}
 G=T_{a_0}K_J\cdots T_{a_{\ell-1}}K_J
\end{equation*}
has eigenvector $(1,x,q(x))$ with eigenvalue $\lambda=\prod_{i=0}^{\ell-1}q(x_i)>1$, because $q(x_i)$ is the reciprocal of the preceding remainder value, with indices read cyclically. The spectrum also contains $\lambda^{-1}$. The two associated real null lines span a plane of signature $(1,1)$, whose orthogonal complement is positive definite. Consequently both eigenlines are simple and all other eigenvalues have absolute value one.

As $G$ is integral unimodular, $\lambda$ is an algebraic unit. Its irreducible polynomial must contain $\lambda^{-1}$ among its roots, since otherwise the absolute value of its algebraic norm would be $\lambda>1$. Its other conjugates occur in nonreal conjugate pairs on the unit circle, as a real conjugate of absolute value one would be a rational root $\pm1$. Hence its degree is even and at most $m+2$. The eigenline, being simple, has a normalized vector defined over $\Q(\lambda)$, so the field generated by the coordinates of $x$ is contained in $\Q(\lambda)$. Conversely $\lambda$ is the first coordinate of $G(1,x,q(x))$, hence belongs to the field generated by the coordinates of $x$. These fields are equal. A finite preperiod consists of rational translations and inversion, which preserve the generated field in both directions. This proves the assertion for eventually periodic expansions.
\end{proof}

\subsection{Examples of maximal degree}
The degree bounds in Theorem~\ref{thm:period} are attained in the radial models of $A_3$ and $D_4$. In both cases the roots have $q$-value one. If all partial quotients in a proposed period have norm three, each map $y\mapsto a+\iota_0(y)$ takes the closed ball of radius $1/2$ about the next partial quotient into the open ball of radius $1/2$ about $a$, since $|y|\ge5/2$. By~\eqref{eq:conformal} it is Lipschitz there with constant at most $4/25$. The cyclic composition has a unique fixed point by the contraction mapping theorem. Since each partial quotient is at distance less than $1/2$ from the corresponding complete quotient, it is the unique nearest lattice point.

In $A_3=\{v\in\Z^4:\sum_i v_i=0\}$ with $q(v)=\sum_i v_i^2/2$, take the roots $u=e_1-e_4$, $v=e_2-e_4$, $w=e_3-e_4$, where $e_i$ are coordinate vectors. Their pairwise $B$-values are one. Consider the period $(3u,3v,3w)$. The cyclic permutation of these roots is a lattice isometry, so uniqueness of the periodic point gives cyclically permuted complete quotients. With $r=1/q(x)$ the first quotient is
\begin{equation*}
 x=\frac3{1-r^3}(u+rv+r^2w).
\end{equation*}
The equation $q(x)=1/r$ gives $(1-r^3)^2=9r(1+r+2r^2+r^3+r^4)$, or
\begin{equation*}
 r^4-10r^3-10r+1=0,
\end{equation*}
after division by $r^2+r+1$. Thus $t=r+r^{-1}$ satisfies $t^2-10t-2=0$, with $t=5+3\sqrt3>2$. If $r$ belonged to $\Q(\sqrt3)$, its real conjugate would have the sum with its reciprocal equal to $5-3\sqrt3\in(-2,2)$, which is impossible. Hence $r$ has degree four. Since $r$ is the ratio of the second to the first coordinate of $x$ in the basis $u,v,w$, and all the coordinates are rational functions of $r$, the field they generate has degree four.

For $D_4$ with the realization of Lemma~\ref{lem:D4}, use the roots
\begin{align*}
 u_1&=(1,-1,0,0),&u_2&=(0,1,-1,0),\\
 u_3&=(0,0,1,-1),&u_4&=(0,0,1,1).
\end{align*}
The period $(3u_1,3u_2,3u_3,3u_4)$ gives a purely periodic point. To compute the degree, the Gram matrix of $B$ in this basis is
\begin{equation*}
 \begin{pmatrix}2&-1&0&0\\-1&2&-1&-1\\0&-1&2&0\\0&-1&0&2\end{pmatrix}.
\end{equation*}
The characteristic polynomial of $T_{3u_1}K\cdots T_{3u_4}K$, obtained from the translation and inversion matrices above, is
\begin{equation*}
 z^6-5235z^5-6366z^4-3044z^3-6366z^2-5235z+1.
\end{equation*}
On dividing by $z^3$ and setting $t=z+z^{-1}$, we obtain
\begin{equation*}
 f(t)=t^3-5235t^2-6369t+7426.
\end{equation*}
This polynomial is irreducible modulo five, where it is $t^3+t+1$. By the signs at the endpoints its three real roots lie in $(-2,-1)$, $(0,1)$ and $(5236,5237)$. For the root $t>2$, the number $t^2-4$ is not a square in the totally real field $\Q(t)$, since it is negative at two real embeddings. Therefore $z^2-tz+1$ is irreducible over $\Q(t)$, and the real eigenvalue $\lambda>1$ has degree six. By the argument in Theorem~\ref{thm:period}, so does the field generated by the coordinates of the periodic point.

\subsection{An example with covering radius greater than one}
Rational termination and convergence are possible even when $E(q)>1$. For $z=x+y\sqrt{-2}$ write
\begin{equation*}
 C(z)=\begin{pmatrix}x&-2y\\y&x\end{pmatrix},\qquad
 M(z)=\begin{pmatrix}0&C(z)\\ C(\sqrt{-2}\,z)&0\end{pmatrix}.
\end{equation*}
These matrices form a two-dimensional space of matrices of order four defined over $\Q$, closed under inversion, with $M(z)^{-1}=M(1/(\sqrt{-2}\,z))$. The full integral lattice corresponds to $x,y\in\Z$. Here $q=\sqrt2\,q_0$, where $q_0(x,y)=x^2+2y^2$, and $E(q)=3\sqrt2/4>1$. A nearest lattice point is obtained by rounding the two coordinates separately, and the inverse of $(u,v)$ in these coordinates is
\begin{equation*}
 \left(-\frac{v}{q_0(u,v)},-\frac{u}{2q_0(u,v)}\right).
\end{equation*}
For consecutive remainders $r=(u,v)$ and $r'$, where $r\ne0$, we claim that $q(r)q(r')\le9/10$. If $q_0(r)\le3/5$, this follows from $q_0(r')\le3/4$. Otherwise $|u|,|v|\le1/2$ and $|v|>2/5$. Hence the two coordinates of $\iota(r)$ have absolute values in $(8/15,5/6)$ and $[0,5/12)$, respectively. Rounding them gives $|r_1'|<7/15$, $|r_2'|\le5/12$, so
\begin{equation*}
 q_0(r')<(7/15)^2+2(5/12)^2<3/5.
\end{equation*}
This proves the bound for any choice of nearest lattice points.

For rational inputs the denominator index decreases strictly after every two steps, unless the expansion has already terminated. Products of $q$-values over any segment of two or more consecutive remainders are strictly less than one, because $(9/10)(3\sqrt2/4)<1$. They tend to zero exponentially with the segment length. The determinant argument in the proof of Theorem~\ref{thm:convergence} now shows that the projective values of all suffixes of length at least two are finite. A suffix of length one consists of a lattice point and is finite as well. If a suffix used as a denominator were zero, the next longer suffix would have value infinity. Hence all the required inverses exist. The identity~\eqref{eq:error} still holds, and the convergents tend to the input.

The rational input with coordinates $x=(-2/7,-2/7)$ has first two partial quotients $0,(1,1)$ and convergent $c=(-1/3,-1/6)$. The rational point $s=(-1/3,-1/3)$ satisfies
\begin{equation*}
 d(M(s))=9<18=d(M(c)),\qquad q_0(x-s)=1/147<3/98=q_0(x-c),
\end{equation*}
where the indices follow by taking the Smith normal forms of the two rational off-diagonal blocks. Thus the convergent $c$ is not a best approximation of the first kind.

\end{document}